%% file: main.tex
\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[left=23mm,right=23mm,top=23mm,bottom=22mm,headheight=15pt,headsep=13pt,footskip=26pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,titlesec}
\usepackage[expansion=false]{microtype}
\usepackage{hyperref}
\definecolor{ink}{HTML}{152F43}
\definecolor{accent}{HTML}{006862}
\definecolor{muted}{HTML}{465E70}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,
pdfauthor={Daniel Kanaan},pdftitle={Regular real embeddings of three minimally rigid graphs in three dimensions},
pdfsubject={Regular embeddings of spatial bar-and-joint frameworks}}
\fancypagestyle{first}{\fancyhead{}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\thesection}{.65em}{}
\titlespacing{\section}{0pt}{11pt}{6pt}
\titleformat{\subsection}{\large\bfseries\color{accent}}{\thesubsection}{.7em}{}
\titlespacing{\subsection}{0pt}{9pt}{4pt}
\newcommand{\lead}[1]{\textbf{\color{accent}#1.}\enspace}
\newcommand{\rr}{r_{\mathrm{reg}}}
\newcommand{\RR}{R_{3,\mathrm{reg}}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\G}{G_{160}}
\newcommand{\HH}{G_{448}}
\newcommand{\K}{G_{1664}}
\newcommand{\SE}{\mathrm{SE}(3)}
\newcommand{\threeedges}[5]{$(#1,#2)$ & #3 & #4 & #5\\}
\newcommand{\oneedge}[3]{$(#1,#2)$ & \texttt{#3}\\}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert_\infty}
\renewcommand{\arraystretch}{1.13}
\begin{document}
\thispagestyle{first}
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}
\begin{center}
{\huge\bfseries\color{ink} Regular real embeddings of three\\[3pt] minimally rigid graphs in three dimensions\par}
\vspace{6pt}
{\large Daniel Kanaan\par}
{\small Independent researcher, France\quad
\href{https://orcid.org/0009-0006-5641-1345}{ORCID 0009-0006-5641-1345}\par}
\end{center}
\begin{abstract}
We count regular real embeddings of three labelled graphs in $\R^3$ with prescribed edge lengths, up to translations and proper rotations. On the eight-vertex graph $G_{160}$, the maximum regular count is 160. We exhibit three integer squared-length assignments for which the entire affine complex solution set consists of 160 classes with real representatives. On $G_{448}$ and $G_{1664}$ we certify at least 384 and 1,280 regular real classes, respectively. Gluing the ten-vertex example along a tetrahedron gives at least $2\cdot640^k$ classes on $4+6k$ vertices and an exponential lower bound with base $640^{1/6}$. The TeX sources include all 1,072 integer box centres. A separate Lean formalization uses compiled evaluation for finite certificate checks.
\end{abstract}
\section{Counting real realizations}
Bartzos et al.\ asked for the exact real count attainable on $\G$ after finding 132 embeddings \cite[Section~5]{issac}. We address the regular case. For large graphs, the tetrahedral construction in \cite{b2} gives a factor $396^{1/6}$ per vertex. A separate proposal under review \cite{chain} gives $64^{1/4}=2\sqrt{2}$ using a chain. Section~5 gives $640^{1/6}$ by increasing the number of real extensions of a fixed tetrahedron.

For a simple labelled graph $G=(V,E)$ on $n\ge4$ vertices with $m=3n-6$ edges, define
\[
  F_G(p)_{ij}=\sum_{\nu=1}^3(p_{i\nu}-p_{j\nu})^2,\qquad ij\in E .
\]
Fix a single positive vector $s$ of squared lengths. We count injective solutions of $F_G(p)=s$ in $\R^3$ modulo translations and proper rotations. Edges may cross. Vertex labels are fixed and mirror images count separately whenever distinct modulo $\SE$. A realization is regular if $\operatorname{rank}DF_G=m$. Write $\rr(G)$ for the maximum, over $s>0$, of the number of such regular real classes at $s$.

\lead{Theorem 1}The graphs below are minimally rigid in $\R^3$ and satisfy the stated bounds. Each witness in the last column is a separate assignment of squared lengths.
\begin{center}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lrrrrl@{}}
\toprule
Graph & Encoding & $n$ & $m$ & $\rr(G)$ & Witnesses\\ \midrule
$\G$ & 49724126 & 8 & 18 & $=160$ & $S,E,F$\\
$\HH$ & 4076665507 & 9 & 21 & $\ge 384$ & $A$\\
$\K$ & 4894450217603 & 10 & 24 & $\ge 1\,280$ & $B$\\ \bottomrule
\end{tabular*}
\end{center}
The subscripts refer to the complex counts reported by Grasegger, Koutschan and Tsigaridas \cite[Tables 16--17]{gkt}. They identify graphs. The proof of the upper bound for $\G$ in Section~4 is independent of those computations.

The definition in \cite{issac} allows any finite real fibre, potentially including singular placements. Our upper bound counts regular classes for arbitrary lengths. For $S,E,F$ separately, Proposition~3 excludes even an extra singular affine solution. The maxima for $\HH$ and $\K$ remain undetermined here. Section~6 compares the results with previous work.
\newpage
\section{A finite test for real solutions}
\subsection{Fixing the frame}
Take an ordered triangle $(a,b,c)$ of edges of $G$. Set
\[
 p_a=0,\qquad p_b=(u,0,0),\qquad p_c=(v,w,0),\qquad u,w>0 .
\]
There are $m$ free coordinates, including $u,v,w$. Order them by increasing vertex label, then by $x,y,z$, skipping the six fixed zero entries. Order the equations lexicographically by the pair $i<j$. An ordered noncollinear triangle determines an oriented orthonormal frame. Each such orbit therefore meets this slice exactly once. Reflection in the coordinate plane reverses all free $z$ coordinates and preserves the equations.

We use a grid of spacing $1/N$ for the centres. Set
\[
 N=10^{50},\qquad D=N^2,\qquad L=10^{28},\qquad
 f(X)=F_G(P(X))-Ds .
\]
Here $P(X)$ places the entries of $X$ in the free slots and fills the remaining slots with zeros. A root represents the physical placement $P(X)/N$. A cube of radius $L$ in grid units has physical radius $10^{-22}$.

\subsection{The contraction inequality}
The following real test uses a preconditioned fixed-point map, as in Krawczyk-type certification \cite{brt,b1}. The proof below uses only a row bound and the contraction theorem.

For a centre $C\in\mathbb Z^m$, let $J=f'(C)$ denote the derivative, and take an integer $m\times m$ matrix $U$. The vector norm is the maximum norm and the matrix norm is its induced maximum row sum. Define
\begin{equation}\label{err}
 q=\frac{1}{D}\max_i\left(\sum_j |D\delta_{ij}-(UJ)_{ij}|
      +24L\sum_k|U_{ik}|\right),\qquad
 \eta=\frac{\norm{Uf(C)}}{LD}.
\end{equation}
\lead{Lemma 2}If $q+\eta<1$, the closed cube $\norm{X-C}\le L$ contains exactly one real root of $f$. Its derivative is invertible.

\begin{proof}
A row for edge $ij$ has at most six nonzero derivative entries, of the form $\pm2(P_{i\nu}-P_{j\nu})$. Each entry changes by at most $4L$ in the cube. Thus the sum of absolute changes in each row is at most $24L$. By the triangle inequality, the derivative of
\[
 T(X)=X-D^{-1}U f(X)
\]
has norm at most $q$ everywhere in the cube. As $\norm{T(C)-C}=L\eta$, every point of the cube is mapped to within $(q+\eta)L$ of $C$. The contraction theorem provides a unique fixed point. At every point in the cube, $D^{-1}U f'(X)$ differs from the identity by a matrix of norm strictly below one. This product is invertible, so each square factor is invertible. Hence the fixed point is a root, and every root in the cube must be that fixed point.
\end{proof}
In the eight-vertex frame the first three free entries are $x_1,x_2,y_2$. The row for edge $12$ begins
\[
  \big(2(x_1-x_2),\,2(x_2-x_1),\,2y_2\big)
\]
and its other entries are zero. The row for $13$ has only one nonzero entry, $2x_1$. Both equations remain in the system because $u,v,w$ are variables.

The reduced derivative at a certified root is an invertible submatrix of the full rigidity derivative, up to a nonzero scale. The full rank $m$ also proves minimal infinitesimal rigidity, since the noncollinear frame gives six independent infinitesimal motions and deleting any row lowers the rank. A nonzero maximal minor also gives the generic rank \cite{ar}.
\newpage
\section{Reproducing the certificates}
\lead{Data format}Appendix A gives the edge list and squared lengths of each assignment. The source files \texttt{tableSEF.tex}, \texttt{tableA.tex} and \texttt{tableB.tex} also contain the centres as decimal integer data in comment lines starting with \texttt{\%C}. Each line gives the label, a one-based row number within the label and the $m$ signed coordinates in the order of Section 2. Only one centre of each reflected pair is stored.

\lead{Reconstructing the integer matrix}The following fixed-point elimination specifies one reproducible choice of $U$. It only proposes a matrix. The exact test \eqref{err} establishes its adequacy. Form $H=[J\mid NI_m]$. For $k=1,\ldots,m$ do the following actions in order.
\begin{enumerate}
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}\setlength{\topsep}{3pt}
\item Choose the smallest $r\ge k$ maximizing $|H_{rk}|$ and swap rows $r$ and $k$. Require $h=H_{kk}\ne0$.
\item For every $j>k$ through $2m$ replace $H_{kj}$ by $\lfloor NH_{kj}/h\rfloor$.
\item For $i\ne k$ and $j>k$ replace $H_{ij}$ by $H_{ij}-\lfloor H_{ik}H_{kj}/N\rfloor$, using the updated pivot row. Columns through $k$ need no further changes at this step.
\end{enumerate}
Take the final right half of $H$ as $U$. All floors are toward negative infinity. No rounding is used when testing \eqref{err}. The following upper bounds are rounded upward separately after taking the maximum over the listed centres.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ccrrrrr@{}}
\toprule
Set & $(a,b,c)$ & Centres & $m$ & $\lceil10^{30}\max q\rceil$ & $\lceil10^{30}\max\eta\rceil$ & Classes\\\midrule
$S$ & $(3,1,2)$ & 80&18&9\,010\,322\,625\,212&50&160\\
$E$ & $(3,1,2)$ & 80&18&531\,579\,467\,114&50&160\\
$F$ & $(3,1,2)$ & 80&18&117\,037\,248\,132&50&160\\
$A$ & $(4,6,5)$ &192&21&896\,468\,223&279&384\\
$B$ & $(7,5,6)$ &640&24&68\,677\,741\,196&442&1\,280\\\bottomrule
\end{tabular*}
\end{center}
\lead{Separation}Three further integer comparisons complete each test. At every centre the frame entries $u$ and $w$ in grid units exceed $L$. Every pair of vertex rows of $P(C)$ differs by more than $2L$ in at least one coordinate. Finally, within each assignment form the list of centres augmented by their reflections. Every pair of distinct list positions differs by more than $2L$ in some free coordinate. All comparisons hold. For $B$ we also check that the grid height of vertex 2 exceeds $L$ in each stored centre.

Consequently the frame signs and vertex separation persist throughout each cube, and all enlarged lists consist of disjoint cubes. Reflection carries a certified root to a regular root in the reflected cube. The uniqueness of the frame then gives the five lower bounds independently. In particular, adding the three counts on $\G$ would mix distinct squared-length vectors.

\lead{Scale of the check}For $B$, for example, the list contains $640$ stored centres of dimension 24. This requires $15\,360$ row checks and $\binom{1280}{2}=818\,560$ pairwise comparisons after reflection. Its table gives $q\le 68\,677\,741\,196\cdot 10^{-30}$ and $\eta\le442\cdot 10^{-30}$. The boxes thus pass the strict inequality of Lemma 2 with room to spare. This slack concerns the proof for fixed squared lengths. It does not measure how far the lengths can be varied.
\par\lead{Certificate names}The larger examples $A$ and $B$ correspond respectively to the certificates named \texttt{A448S} and \texttt{A1664S}. The three eight-vertex examples correspond to \texttt{simple}, \texttt{equilibre} and \texttt{fin}, respectively.

\newpage
\section{Why the eight-vertex bound is sharp}
\lead{Proposition 3}For any positive squared lengths on $\G$ there are at most 160 regular real classes. For each of $S,E,F$, there are exactly 160 affine complex classes, all with real representatives.

\begin{proof}
A regular real solution has a noncollinear triangle $123$. Otherwise the three edge rows of that triangle are dependent. Pin this triangle pointwise in a common frame. The six-dimensional kernel of $DF_G$ consists of infinitesimal direct motions. A motion fixing three noncollinear points has zero velocity everywhere. Deleting the three triangle equations and retaining the fifteen free coordinates therefore gives a nonsingular square derivative.

\lead{A block system}For $i=4,\ldots,8$, adjoin a variable $w_i$ and put $X_i=(p_i,w_i)$. For a pinned vertex set $w_i=p_i\cdot p_i$. We use the sphere equations of \cite{bes}. The equations are
\[
  w_i-p_i\cdot p_i=0,\qquad
  w_i+w_j-2p_i\cdot p_j-s_{ij}=0
\]
for the five free vertices and fifteen remaining edges, respectively. Over $\C$ the dot product is bilinear. Eliminating the five $w_i$ preserves the solutions and nonsingularity by the identity derivative in these variables in the first five equations.

\lead{The count}Use the isolated-zero form of multihomogeneous B\'ezout \cite[Thm.~5.1]{dms}. Homogenize each equation separately in each of the five blocks. In the product of projective spaces $(\mathbb P^4)^5$, write $A,B,C,D,E$ for the five hyperplane classes in order. The degree of a norm equation is two in its own block. Each edge equation has degree at most one in each free endpoint block. The five norm equations therefore give $2^5ABCDE$. The eight edges to pinned vertices give $A^2BC^2D^2E$. The remaining edges, in order, are $45,47,56,57,58,68,78$. Hence the bound for isolated nonsingular roots is
\begin{align*}
 2^5 [AB^2CDE^2]\,(A+B)(A+D)(B+C)(B+D)(B+E)(C+E)(D+E)
  =2^5\cdot 5=160 .
\end{align*}
Indeed, the five choices of a letter from each successive factor are
\[
 \mathtt{ADBBECE},\quad\mathtt{ADCBBEE},\quad\mathtt{BABDECE},
 \quad\mathtt{BACBEED},\quad\mathtt{BACDBEE}.
\]
The isolated-zero bound applies in the presence of positive-dimensional components, including components at infinity. Every nonsingular affine root is isolated.

\lead{Exhaustion}For each of $S,E,F$ the frame signs in Section~3 give a nonsingular Gram matrix for the two edge vectors of the pinned triangle. A complex placement can therefore be put in the same frame by a unique direct complex isometry, using the two independent differences and their cross product. The 160 real solutions from Section 3 stay nonsingular over $\C$ since their nonzero Jacobian determinants remain nonzero. Suppose $y$ is any additional affine zero of the lifted system, possibly on a positive-dimensional component. Assign each equation to a block using the first word above for the seven free edges and the forced blocks for all other equations. Exactly four equations are assigned to each block. Match them bijectively to its four coordinates.

Write $f_i$ for the lifted equations, $z_{\pi(i)}$ for the matched coordinate and replace $f_i(z)$ by
\[
 f_i(z)+t\big(z_{\pi(i)}-y_{\pi(i)}\big).
\]
This perturbation respects every block degree and fixes $y$. The perturbed derivative at $y$ is $J_y+tP$ for a permutation matrix $P$. The determinant has nonzero leading coefficient $\det P$. For arbitrarily small $t$ outside its finite zero set, $y$ is nonsingular and the 160 old simple zeros persist in disjoint neighbourhoods avoiding $y$, by the implicit function theorem. This contradicts the bound.
\end{proof}
Here the complex group consists of translations and determinant-one orthogonal matrices over $\C$. Each orbit has a real representative. For comparison, \cite{f0} uses a different degree argument and perturbation to exhaust a fibre containing nonreal solutions.
\newpage
\section{Gluing along a tetrahedron}
We specialize the fan construction \cite[Eq.~(4)]{gkt}, its real version \cite[Thm.~3]{belt} and the tetrahedral construction in \cite{b1,b2}. We choose the lengths outside the base separately for each copy to preserve injectivity.

\lead{Corollary 4}For each integer $k\ge0$ there is a minimally rigid graph on $4+6k$ vertices with at least $2\cdot640^k$ regular real realizations for a single choice of its edge lengths.

\begin{proof}
In witness $B$, vertices $2,5,6,7$ induce a complete graph. Put $s_{ii}=0$ and use symmetric indices. For $i,j\in\{5,6,7\}$ set $M_{ij}=s_{2i}+s_{2j}-s_{ij}$. Substitution from Appendix A gives
\[
 3\cdot10^{95}<\det M<4\cdot10^{95}.
\]
Since $M$ is twice the Gram matrix at vertex 2, the base tetrahedron is nondegenerate. In each certified mirror pair, exactly one member has a given base orientation. Fix the base in that orientation. Each of the 640 selected classes has a unique representative with exactly that base.

The 18 remaining edges give a square system for the 18 coordinates of the six free vertices. Any vector in its derivative kernel extends by zero on the base to an infinitesimal motion of the full graph. Regularity makes this a rigid motion, and the fixed tetrahedron forces it to vanish. The inverse function theorem gives 640 disjoint local solution branches on a common open neighbourhood of the 18 remaining squared lengths. Shrink the neighbourhood to preserve regularity and injectivity in all branches.

For $k=0$ take the tetrahedron alone. Otherwise take $k$ copies sharing only the base. Choose the lengths successively. When adding a copy, collect the positions of every vertex of every selected placement in all earlier copies into one finite forbidden set. Include the four anchors. Each inverse branch is a local diffeomorphism, so its projection to any free vertex is a submersion. Prescribing one of the forbidden positions therefore cuts out a relatively closed subset with empty interior in the common open neighbourhood. Their finite union still has empty interior. One choice of the 18 squared lengths avoids all collisions for all 640 branches at once. This choice may differ between copies.

There are now at least $640^k$ distinct placements with this oriented base. The derivative with the base fixed is block diagonal with invertible blocks. An infinitesimal motion of the base is rigid and can be subtracted first, proving infinitesimal rigidity of the full framework. The graph has $6+18k=3(4+6k)-6$ edges. Reflecting the entire framework doubles the count, since the base has opposite orientation.
\end{proof}

\lead{Every order from four onwards}Let $\RR(n)$ be the maximum regular count over minimally rigid labelled graphs on $n$ vertices. For $n=4+6k+j$ with $k\ge0$ and $0\le j<6$, join each of $j$ new vertices to the same three base vertices $5,6,7$. Choose each new point off their plane and away from the finite set of existing placements and their reflected images in that plane. Its three distances give two distinct positions with independent derivative rows. Choosing the points successively preserves injectivity for every choice. Thus
\[
 \RR(n)\ \ge\ 2^{j+1}\cdot 640^k,\qquad \beta=640^{1/6},
 \qquad 2.935598<640^{1/6}<2.935599 .
\]
Since $4+j\le 9$, the bound is at least $(2/\beta^9)\beta^n$, so $\RR(n)=\Omega(\beta^n)$. This maximum is finite. Every regular placement admits a noncollinear triple as a frame, regardless of adjacency. The slice of Section~2 is transverse to direct motions. Its regular roots are therefore isolated and B\'ezout bounds their number by $2^m$. At each order there are finitely many choices of graph and frame.

\lead{Growth factor}Besevic's second example \cite{b2} gives 396 choices per orientation. Our example gives 640. Each copy adds six vertices, which accounts for the sixth root. The factor of two for the orientation of the common base occurs only once.
\newpage
\input{discussion}
\newpage
\appendix
\section{Exact squared lengths}\label{app}
All pairs below are unordered edges with one-based labels. Read the upper adjacency triangle in lexicographic order, most significant bit first. For $\G$ the displayed labels give 261343931. Mapping labels $1,\ldots,8$ to $(5,7,3,2,8,4,6,1)$ gives 49724126. The other tables already use the encodings of Theorem 1.
\subsection{Eight vertices}
The ratios of longest to shortest bar, $\sqrt{\max_e s_e/\min_e s_e}$, are approximately $858.38$ for $S$, $309.60$ for $E$ and $298.39$ for $F$.
\begingroup\renewcommand{\arraystretch}{1.08}
\input{tableSEF.tex}
\endgroup
\subsection{Geometry of the three assignments}
In $S$ the identities $s_{14}=s_{13}+s_{34}$ and $s_{47}=s_{37}+s_{34}$ force the vectors from vertex 3 to vertices 1 and 7 to be perpendicular to the bar $34$. In $E$ the corresponding identities are
\[
 s_{13}=17\,677+4=s_{14}+s_{34},\qquad
 s_{37}=870+4=s_{47}+s_{34}.
\]
Thus the corresponding right angles are at vertex 4. In addition $s_{15}=s_{28}$ and $s_{58}=s_{68}$, leaving just sixteen distinct entries in $E$. In $F$ neither of the displayed equalities for $E$ holds. The same extremal count persists in all three examples.

\subsection{How the eight-vertex examples were found}In a fixed slice let $p^{(j)}$ run through representatives from distinct reflected pairs of solutions. A common change $\Delta s$ in the squared lengths predicts displacements by
\[
 DF_G(p^{(j)})_{\mathrm{slice}}\Delta p^{(j)}=\Delta s .
\]
A single right-hand side couples all 80 branches. A linear program sought to reduce the bar ratio while monitoring branch separation and Jacobian determinants. Least-squares and Newton corrections refined the candidates. Rounding the squared lengths gave integer data. Only the final assignments enter the contraction proof. No claim about a path connecting the columns is needed.

\newpage
\subsection{Nine and ten vertices}
The left table specifies $A$ on $\HH$ and the right table specifies $B$ on $\K$. For the exact centres of the boxes, use the data lines of the two source tables in the frames specified in Section 3.
\par\smallskip
\noindent\begin{minipage}[t]{.484\linewidth}
\vspace{0pt}\footnotesize\setlength{\tabcolsep}{1pt}\renewcommand{\arraystretch}{1.06}
\input{tableA.tex}
\end{minipage}\hfill
\begin{minipage}[t]{.484\linewidth}
\vspace{0pt}\footnotesize\setlength{\tabcolsep}{1pt}\renewcommand{\arraystretch}{1.06}
\input{tableB.tex}
\end{minipage}
\par
\lead{Scope}The assignments $A,B$ are separate examples. No transfer of edge lengths from $S,E,F$ is assumed. The tables and the matrix reconstruction in Section~3 suffice to verify the two examples. The numerical search histories for $A,B$ are not part of the proof package.

\lead{Scale}The longest-to-shortest bar ratios are about $7.95\times10^3$ for $A$ and $3.77\times10^7$ for $B$. The integer tests avoid loss of precision from this disparity. These examples establish existence. A tolerance for fabrication or an optimum ratio would require a separate analysis.

\section{Contributions and use of artificial intelligence}
Daniel Kanaan conceived the project and directed the research. Drawing in particular on his earlier work on Grassmann--Cayley algebra, he guided the choice of methods, proposed changes in geometric representation and search space, directed the work on generalization and developed approaches based on symmetries and volumes. He also set the requirements for formal verification.

ChatGPT contributed substantially to the development of mathematical constructions, proofs, literature searches, programming, numerical experiments, formalization in Lean and the writing of the manuscript.

OpenAI's ChatGPT drafted most of the text and ran the search and verification programs. The arithmetic and Lean checks described in Section~6 were part of the same AI-assisted workflow. They do not constitute independent human peer review or establish priority.
\newpage
\input{references}
\end{document}

%% file: discussion.tex
\section{Comparison and reproducibility}
\subsection{Which counts can be compared?}
The table lists real counts with reflections counted separately. The earlier values are taken from the cited works. We have not audited the cited proof packages.
\begin{center}
\small
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
Graph & Earlier real counts and status & Present regular count\\\midrule
$\G$ & 132 in \cite{issac,belt}, 144 in \cite{b1,f0} & $160$ exactly\\
$\HH$ & 248, heuristic result under this label in \cite[Table 4]{b1} & $\ge 384$\\
$\K$ & 780 in \cite{b1}, increased to 792 in \cite{b2} & $\ge 1\,280$\\
\bottomrule
\end{tabular*}
\end{center}
The papers \cite{issac,belt} describe the same 132-embedding example. The spatial study \cite{f0} reports 144 real and 16 nonreal solutions in a neighbourhood of a different assignment. Its degree argument uses Cayley--Menger determinants. Section~4 uses one coordinate block per free vertex. For each of $S,E,F$ the 160 simple real classes use the entire bound. The value 248 is heuristic.

The spatial counts in \cite{gkt} were obtained by a probabilistic computation. See also \cite{gr} for computational work on realization numbers. In particular, we do not use 448 or 1,664 as proved upper bounds. Section~5 increases the number of real choices per copy and proves that a single choice of lengths per copy works for all combinations of branches.

\subsection{What can be reproduced?}
\lead{Search}Earlier trials freed a bar and used intersections of spheres to search for closures, following the coupler-curve approach in \cite{issac,belt}. The experiments included the published 132-embedding example \cite{belt}. Simultaneous parameter updates by local linearization have precedents in mechanism design \cite{diet}, polynomial continuation \cite{gh} and spatial graph searches \cite{b1,b2}.

\lead{Geometric motivation}Kanaan et al.\ \cite{kwcc} used Grassmann--Cayley algebra to study singularities of parallel manipulators via dependencies among Pl\"ucker vectors. This perspective guided our early work on $\G$. We used signs of oriented tetrahedral volumes to distinguish branches arising from sphere intersections. The certificates establish regularity directly from the reduced Jacobian in Section~2.

\lead{Arithmetic}Given the TeX tables, \texttt{verify\_article.py} reconstructs the matrices in Section~3, repeats the integer comparisons and matches every edge, squared length, centre and matrix against the Lean inputs. It also checks the five coefficient words and the determinant in Section~5. No search history or random seed is needed.

\lead{Lean proofs}We use \href{https://github.com/leanprover/lean4/releases/tag/v4.36.0}{Lean 4.36.0} and \href{https://github.com/leanprover-community/mathlib4/tree/v4.36.0}{Mathlib v4.36.0}. The file \texttt{Article.lean} lists the entry points and prints their axiom dependencies. In \texttt{G160.Page4.proposition3} the bound is proved by affine polynomial interpolation with the same block degrees. This route avoids importing the projective theorem. The perturbation argument excludes even a nonisolated extra zero. The formal results for $A$ and $B$ use a Boolean index to distinguish the two members of each pair, giving $2\cdot192$ and $2\cdot640$ placements.

\texttt{Spatial.corollary4} constructs the family on $4+6k$ vertices. The theorems \texttt{Spatial.padded} and \texttt{Spatial.asymptotic} give the intermediate orders and a positive constant times $\beta^n$ for every $n\ge4$. Their conclusions are existence statements, so the formalization needs no definition of a maximum over all graphs.

\lead{Dependencies}The general exhaustion and gluing arguments use only standard Lean axioms. The concrete certificates for $S,E,F,A,B$ use \texttt{native\_decide} for finite computations. Their conclusions depend on compiled evaluation. Replaying the modules with \texttt{leanchecker} retains that dependence. The regular maximum theorem \texttt{G160.maximum} uses a separate eight-vertex witness and only standard Lean axioms.

%% file: tableSEF.tex
\begin{center}
\small\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}crrr@{}}
\toprule Edge & $S$ & $E$ & $F$ \\ \midrule
\threeedges{1}{2}{120996}{38212}{92287765037}
\threeedges{1}{3}{62042}{17681}{42577996430}
\threeedges{1}{4}{62043}{17677}{42567730505}
\threeedges{1}{5}{199894}{203291}{469764494126}
\threeedges{1}{6}{385626}{230058}{532128579115}
\threeedges{2}{3}{58785}{21113}{51159178801}
\threeedges{2}{6}{200023}{143368}{329833701937}
\threeedges{2}{7}{61023}{21406}{51937801864}
\threeedges{2}{8}{430297}{203291}{481463753884}
\threeedges{3}{4}{1}{4}{10000000}
\threeedges{3}{7}{2277}{874}{2204256393}
\threeedges{4}{5}{136392}{185619}{427156916675}
\threeedges{4}{7}{2278}{870}{2194324216}
\threeedges{5}{6}{269538}{307392}{704282258138}
\threeedges{5}{7}{139136}{186488}{429333794554}
\threeedges{5}{8}{520163}{383411}{890343926130}
\threeedges{6}{8}{736824}{383411}{890316704270}
\threeedges{7}{8}{321365}{173899}{411195485278}
\bottomrule\end{tabular*}\end{center}

%% file: tableA.tex
\begin{center}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}cr@{}}
\toprule Edge & Squared length, witness $A$ \\ \midrule
\oneedge{1}{6}{5741976494771503459913649049233}
\oneedge{1}{7}{5516592214238473408870595840627216}
\oneedge{1}{8}{48390297361708664141385812861492216929}
\oneedge{1}{9}{4166529175090408437279937471729}
\oneedge{2}{5}{14806364816460041980856230462293260544}
\oneedge{2}{7}{14811995028957515147089992640832384833}
\oneedge{2}{8}{63207477627847927950467397202820614400}
\oneedge{2}{9}{14806364872137373989593104682900297984}
\oneedge{3}{4}{16664610483234783932482678201562500}
\oneedge{3}{5}{16686387604158628523507595564878529}
\oneedge{3}{6}{16664267175096269881023835959226729}
\oneedge{3}{9}{16664127735431173680265025395696729}
\oneedge{4}{5}{29312175316905802079872160261041}
\oneedge{4}{6}{1000027071582147160033872685156}
\oneedge{4}{7}{5513014359519281209648181453197249}
\oneedge{4}{8}{48390288399186449570654677340839700617}
\oneedge{5}{6}{19673628261655560204072161846761}
\oneedge{5}{8}{48390292283484724037570524256267730944}
\oneedge{6}{7}{5512877792732210517607796571697769}
\oneedge{7}{9}{5512677857842444580630495316044816}
\oneedge{8}{9}{48390285722419903388508142485232935488}
\bottomrule\end{tabular*}\end{center}

%% file: tableB.tex
\begin{center}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}cr@{}}
\toprule Edge & Squared length, witness $B$ \\ \midrule
\oneedge{1}{4}{9700738439824837953579292365542112}
\oneedge{1}{8}{5818124662719206767502076065626}
\oneedge{1}{9}{1932016347415652893445996704698226180}
\oneedge{1}{10}{11802172165597152705571}
\oneedge{2}{5}{30199314409020522152668797020536329}
\oneedge{2}{6}{30230129003595286534829830213355025}
\oneedge{2}{7}{30199422388718449004132881662361600}
\oneedge{2}{10}{30199090343981391236007804032934224}
\oneedge{3}{6}{14802019985757215956964358951391391732}
\oneedge{3}{7}{14801992611905183670336347727851675185}
\oneedge{3}{8}{14801997783945474342830641695176944811}
\oneedge{3}{9}{16734008013081666409226436241651878804}
\oneedge{3}{10}{14801991965259451208591509374975046291}
\oneedge{4}{5}{9700995834640848441563740501918656}
\oneedge{4}{7}{9701051426625172342447791967269284}
\oneedge{4}{8}{9706535203864457652963063824525579}
\oneedge{4}{9}{1941717044240192110142141854562081237}
\oneedge{5}{6}{26729910769810204159857434995776}
\oneedge{5}{7}{1000010162789834443101063348049}
\oneedge{5}{8}{7617362181031075255579274865526}
\oneedge{6}{7}{37801592288262954803857518116644}
\oneedge{6}{9}{1932016382768260417844218477939068049}
\oneedge{8}{10}{5818124650936764056432009640667}
\oneedge{9}{10}{1932016347415630670630691449663557540}
\bottomrule\end{tabular*}\end{center}

%% file: references.tex
\begingroup\small

\par\smallskip\textit{Reference conventions.} Section, theorem and table numbers refer to the linked preprint versions. Hexagon items are preprints. The two Foundation-0 contributions are repository materials.
\endgroup